\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={The hyperbolic cost of avoiding Fisher zeros in the planar Ising model},pdfauthor={Reperta Laboratory, Jehu Lara}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}\newcommand{\DD}{\mathbb D}
\DeclareMathOperator{\re}{Re}\DeclareMathOperator{\im}{Im}\DeclareMathOperator{\arsinh}{arsinh}
\title{The hyperbolic cost of avoiding Fisher zeros\\ in the planar Ising model}
\author{Reperta Laboratory \and Jehu Lara}
\date{26 December 2026\\[2pt]{\small Version 1.0}}
\begin{document}
\maketitle
\begin{abstract}
Let $Z_n$ be the partition function of a lattice model on the torus of side $n$, and let $d_n(\beta)$ be the hyperbolic distance from $0$ to $\beta$ in a disc of complex couplings with the zeros of $Z_nZ_{2n}$ removed. An inequality of Bhattacharjee et al.\ for lattice gauge theory, which holds for every finite-range model with the same proof, bounds the doubling defect $2^d\log Z_n-\log Z_{2n}$ in terms of $d_n(\beta)$. Read backwards, it says that if the defect does not vanish, as at a critical point or where several phases coexist, then $d_n(\beta)\ge\log n-\log\log n-C$. For the nearest-neighbour Ising model on the square lattice we find the exact order: $d_n(\beta_c)=\log n+O(1)$, and $d_n(\beta)=2\log n+O(1)$ for $\beta>\beta_c$. The zeros form a wall whose gaps are nowhere longer than $C/n$; reaching it costs $\log n$ and crossing it costs twice as much. We also derive an inequality between the angle at which zeros approach a critical point and the exponent that governs their distance to it. The planar Ising model attains equality.
\end{abstract}


\medskip
\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statements, proofs, programs and text were produced by an AI system (Claude, Anthropic) under the direction of the second author. \textbf{No person has checked the proofs}, no part is formalized, and there has been no independent review. Another AI system made one brief pass over the proof of Lemma~\ref{wall}; it found an ambiguity in the choice of $\gamma_k$, now fixed, and no other error. A second session of the same AI system that wrote the paper went through every step and recomputed the main formulas with separate code. It corrected three inaccurate sentences. That is not an independent review. The numerical checks of Section~\ref{num} support the lemmas but prove nothing.}}

\section{Setting and results}
Lee and Yang \cite{ly} and Fisher \cite{f} explained how a phase transition appears in finite volume: complex zeros of the partition function approach the real axis. We ask how much they must approach it, measured by the cost of walking around them.

\paragraph{Models.} Fix $d\ge1$ and a probability space of spins. On the torus $\Lambda_n=(\Z/n)^d$ let
$H_n=\sum_{x\in\Lambda_n}\sum_{k=1}^{q}\varphi_k\circ\tau_x$, where $\varphi_k$ is a bounded function of the spins in a finite set whose extent in every coordinate direction is at most $r$. Put $A=\sum_k\|\varphi_k\|_\infty$, and
\[
Z_n(z)=\int e^{zH_n}\,d\mu^{\otimes\Lambda_n},\qquad D_n(z)=2^d\log|Z_n(z)|-\log|Z_{2n}(z)| .
\]
Nearest-neighbour interactions have $r=1$. Models with variables on links are covered by attaching the links to sites.

\paragraph{Cost.} Fix $R>0$. Let $G_n$ be the disc $|z|<R$ without the zeros of $Z_nZ_{2n}$. It contains $0$ and the real points of the disc. For $0<\beta<R$ let $d_n(\beta)$ be the distance from $0$ to $\beta$ in the complete metric of curvature $-1$ on $G_n$. The density of this metric at $z$ is at most $2/\delta_n(z)$, with $\delta_n(z)$ the distance from $z$ to the complement of $G_n$. Holomorphic maps do not increase hyperbolic distances. In particular, the distance in a smaller domain is larger.

\begin{thm}[essentially \cite{bh}]\label{gen}
Let $n>r$, $m=\lceil n/r\rceil$ and $\rho=\tanh(d_n(\beta)/2)$. Then
\[
|D_n(\beta)|\le 2^{d+2}AR\,n^d\,\frac{\rho^m}{1-\rho}.
\]
Consequently, if $|D_n(\beta)|\ge\delta>0$ for all large $n$, then for all large $n$
\begin{equation}\label{low}
d_n(\beta)\ \ge\ \log n-\log\log n-\log\big(r(d+1)\big).
\end{equation}
\end{thm}
The first part was proved by Bhattacharjee et al.\ for Wilson's $SU(2)$ theory on four-dimensional tori \cite[Theorem 39]{bh}. They also use it backwards, for $\Z_2$ gauge theory, to show that the zeros accumulate on a real segment. They follow the real segment from $0$ to $\beta$. Taking real parts, as we do, allows any path. We include the short proof because we need the statement for general models. The rate \eqref{low} is an immediate consequence. For the planar Ising model we prove the exact order. We did not find Theorem~\ref{ising} or Lemma~\ref{wall} in the literature, in a short search. For first-order transitions there is a general theory that locates the zeros on a torus up to exponentially small errors \cite{bbckk}; it does not cover a neighbourhood of a critical point.

\begin{thm}\label{ising}
Let $Z_n$ be the partition function of the nearest-neighbour Ising model on the $n\times n$ torus, let $\beta_c=\frac12\log(1+\sqrt2)$ and let $R=2$. As $n\to\infty$,
\[
d_n(\beta)=\begin{cases}O_\beta(1)&(0\le\beta<\beta_c),\\ \log n+O(1)&(\beta=\beta_c),\\ 2\log n+O_\beta(1)&(\beta_c<\beta<2).\end{cases}
\]
\end{thm}
The lower bounds do not use Theorem \ref{gen}. They come from the position of the zeros. Let $s=\sinh2\beta$. For even $N$ the function $Z_N$ is a polynomial in $s$ (Section \ref{lowsec}).
\begin{lem}[the wall]\label{wall}
There are $C$ and $N_0$ such that, for every even $N\ge N_0$, every point of the circle $|s|=1$ is within $C/N$ of a zero of $Z_N$.
\end{lem}
The limiting density of zeros on this circle is classical \cite{lw}: it is proportional to $|\sin y|K(|\sin y|)$ at $s=e^{-iy}$, with $K$ the complete elliptic integral. For the boundary conditions of Brascamp and Kunz \cite{bk} the zeros are explicit and lie on the circle. On the torus they are not explicit. There are of order $n^2$ zeros, so the average gap is of order $n^{-2}$. The lemma says that no gap is longer than $C/n$, the size of the one at $\beta_c$.

\begin{cor}\label{path}
Let $|D_n(\beta)|\ge\delta>0$ for all large $n$. Then every curve of length $\ell$ from $0$ to $\beta$ inside $|z|<R/2$ passes, for $n$ large, at distance at most $(2+o(1))\,\ell/\log n$ from a zero of $Z_nZ_{2n}$.
\end{cor}
\begin{proof}
If the curve stays in $G_n$ and $\delta_n\ge\eta$ along it, then $d_n(\beta)\le2\ell/\eta$. Use \eqref{low}. For large $n$ the resulting $\eta$ is smaller than $R/2$, so the nearest point of the complement is a zero.
\end{proof}

\begin{cor}\label{angle}
Let $\beta_c>0$, $0<\varphi\le\pi$, $y>0$, and let $|D_n(\beta_c)|\ge\delta>0$ for all large $n$. Suppose that there are positive constants $\varepsilon,\varepsilon',c,K$, with $\beta_c+\varepsilon<R$, such that, for all large $n$, $Z_nZ_{2n}$ has no zeros
\begin{itemize}\itemsep1pt
\item[(a)] in the sector $|\arg(\beta_c-z)|<\varphi$, $Kn^{-y}<|z-\beta_c|<\varepsilon$;
\item[(b)] within $c\,n^{-y}$ of the real interval $[\beta_c-3Kn^{-y},\beta_c]$;
\item[(c)] within $\varepsilon'$ of the real interval $[0,\beta_c-\varepsilon/3]$.
\end{itemize}
Then $\varphi\le\pi y/2$.
\end{cor}
\begin{proof}
The parts of $[0,\beta_c]$ in (b) and (c) have bounded cost. In the coordinate $\log(\beta_c-z)$ the region (a) is a rectangle of width $2\varphi$ and length $y\log n+O(1)$. Along its axis the hyperbolic density is $\pi/(2\varphi)$ up to an error that decays exponentially with the distance to the short sides. Hence $d_n(\beta_c)\le\frac{\pi y}{2\varphi}\log n+C$, and \eqref{low} forces $\pi y/(2\varphi)\ge1$.
\end{proof}
In finite-size scaling \cite{ipz,jk} the zeros closest to $\beta_c$ lie at distance of order $n^{-1/\nu}$, with $\nu$ the exponent of the correlation length, and those beyond follow a line that meets the real axis at a definite angle. With $y=1/\nu$, the corollary says that the angle $\varphi$ between this line and the real axis, measured on the side of small $\beta$, satisfies
\begin{equation}\label{nu}
\varphi\le\frac{\pi}{2\nu}.
\end{equation}
There is a simple heuristic reason. If the inverse correlation length continues analytically as $(\beta_c-z)^\nu$, its real part vanishes at the angle $\pi/(2\nu)$, and zeros must appear no later than that. The inequality is empty for $\nu\le1/2$. For the planar Ising model $\nu=1$ and $\varphi=\pi/2$, so there is equality and the constant cannot be improved. We did not find \eqref{nu} in the literature, but our search was short.

\section{Proof of Theorem \ref{gen}}
\emph{Vanishing order.} The coefficient of $z^j$ in $\log Z_n$ at $z=0$ is $1/j!$ times a sum of joint cumulants of $j$ translates of the $\varphi_k$. A cumulant vanishes if the family splits into two independent parts, so only families with connected union of supports contribute. If $jr<n$, such a union has extent at most $jr<n$ in every direction. It lifts to $\Z^d$, uniquely up to translation, and the cumulant depends only on the lift. The coefficient is therefore $n^d$ times a number that does not depend on $n$, and the same number appears for $2n$. Hence the power series of $g=2^d\log Z_n-\log Z_{2n}$ at $0$ has no terms of order $j<n/r$.

\emph{Transport.} Let $p:\DD\to G_n$ be a universal covering with $p(0)=0$, and choose $w$ with $p(w)=\beta$ and $|w|=\rho$. Since $Z_n\circ p$ has no zeros in the disc, it has an analytic logarithm $F_n$ with $F_n(0)=0$, and $\re F_n\le ARn^d$. By Carath\'eodory's inequality the Taylor coefficients of $F_n$ of positive order are at most $2ARn^d$ in modulus. So those of $h=2^dF_n-F_{2n}$ are at most $2^{d+2}ARn^d$. Near $0$ we have $h=g\circ p$ and $p$ is invertible, so $h$ vanishes to order at least $m$. Sum the series at $w$, and note that $\re h(w)=D_n(\beta)$.

\emph{The rate.} We have $1-\rho=2/(e^{d_n}+1)\ge e^{-d_n}$. Suppose that $e^{-d_n}>\kappa\log n/n$ with $\kappa=r(d+1)$. Then $\rho^m\le n^{-\kappa/r}=n^{-(d+1)}$, and $|D_n(\beta)|\le2^{d+2}AR\,n^d\cdot n^{-(d+1)}\cdot n/(\kappa\log n)\to0$, which is excluded for large $n$. \qed

\section{Theorem \ref{ising}: upper bounds}
Here $H_n=\sum\sigma_x\sigma_y$ over the $2n^2$ edges. This section proves the upper bounds and Section \ref{lowsec} the lower bounds.

\subsection{Kaufman's formula}
Let $s=\sinh2\beta=e^{-\zeta}$, so $\beta_c$ is $\zeta=0$, and $0<\beta<\beta_c$ is $\zeta>0$. As a function of $s$, $\beta=\frac12\arsinh s$ is the branch that is positive for $s>0$; it is analytic in the plane without the two cuts $\pm i[1,\infty)$. Let $\mathcal A=\{(2j-1)\pi/n\}$ and $\mathcal B=\{2\pi j/n\}$ be the sets of $n$ antiperiodic and periodic momenta modulo $2\pi$. For real $k$ define $\gamma_k$ by
\begin{equation}\label{gam}
\sinh^2\tfrac{\gamma_k}2=2\sinh^2\tfrac\zeta2+\sin^2\tfrac k2,\qquad\text{equivalently}\qquad \cosh\gamma_k=s+s^{-1}-\cos k .
\end{equation}
For $\re\zeta>0$, that is $|s|<1$, the number $s+s^{-1}$ lies outside $[-2,2]$. Hence $\cosh\gamma_k\notin[-1,1]$, and we choose $\re\gamma_k>0$. This fixes $\gamma_k$ modulo $2\pi i$, which is enough for the products below. If moreover $|\im\zeta|\le\pi/2$, then $\cosh\gamma_k\notin(-\infty,-1]$, because $\re\cosh\gamma_k\ge-1$ and equality forces $\im\cosh\gamma_k\ne0$. In that case we take $|\im\gamma_k|<\pi$, so that $\re\sinh\frac{\gamma_k}2>0$. Kaufman's formula \cite{k} reads
\begin{equation}\label{kauf}
Z_n=2^{-n^2}\,\tfrac12\,E_n(s)\,Q_n,\qquad Q_n=1+2a_n-a_nb_n,
\end{equation}
\[
a_n=\prod_{k\in\mathcal A}\tanh\tfrac{n\gamma_k}2,\qquad b_n=\prod_{k\in\mathcal B}\tanh\tfrac{n\gamma_k}2,\qquad
E_n(s)=\prod_{k,l\in\mathcal A}\big[4(1+s^2-s(\cos k+\cos l))\big]^{1/2}.
\]
(The factor $2^{-n^2}$ comes from our normalized spin measure.) Of the four products in the usual form, the two with mixed boundary conditions are equal by the symmetry $k\leftrightarrow l$. This gives the coefficient $2a_n$. The factors of $E_n$ pair up under $(k,l)\to(-k,-l)$, and for odd $n$ the factor with $k=l=\pi$ is a square. So $E_n$ is a polynomial. Its zeros satisfy $s+s^{-1}=\cos k+\cos l$, hence $|s|=1$, and the zeros nearest to $s=1$ are $e^{\pm i\pi/n}$.

In $b_n$, the factor $k=0$ is $\tanh(n\arsinh(\sqrt2\sinh\frac\zeta2))$, which is analytic and odd at $\zeta=0$. The other factors, and $a_n$, depend on $\zeta$ only through $\sinh^2(\zeta/2)$. So \eqref{kauf} continues analytically across $\zeta=0$, and
\begin{equation}\label{odd}
a_n(-\zeta)=a_n(\zeta),\qquad b_n(-\zeta)=-b_n(\zeta).
\end{equation}
We use \eqref{odd} to define $a_n$ and $b_n$ for $\re\zeta<0$. By uniqueness of analytic continuation \eqref{kauf} then holds for $|s|>1$, $\re s>0$ too.

\subsection{Two lemmas}
\begin{lem}\label{re}
Let $\re\zeta=\xi\in(0,1]$ and $\im\zeta=y$ with $|y|\le\pi/2$. There is an absolute $c_0>0$ with $\re\gamma_k\ge c_0\,\xi$ for all real $k$, and $\re\gamma_k\ge c_0|\sin\frac k2|$ whenever $|\sin\frac k2|\ge2|y|$.
\end{lem}
\begin{proof}
Put $p=\sqrt2\sinh(\zeta/2)$, $\sigma=\sin(k/2)$ and $q=\sinh(\gamma_k/2)$, so $q^2=p^2+\sigma^2$ and $\re q>0$. From $2(\re q)^2=|q^2|+\re q^2$, the derivative of $2(\re q)^2$ in the variable $\sigma^2$ is $1+\re(q^2)/|q^2|\ge0$. Hence $\re q\ge\re p=\sqrt2\sinh\frac\xi2\cos\frac y2\ge\xi/2$. Also $(\re q)^2\ge\re q^2\ge\sigma^2-(\im p)^2$ and $|\im p|\le|y|$, so $\re q\ge\frac12|\sigma|$ if $|\sigma|\ge2|y|$. Finally $\re q=\sinh(\re\frac{\gamma_k}2)\cos(\im\frac{\gamma_k}2)\le\sinh(\re\frac{\gamma_k}2)$, and $\re q$ is bounded, so $\re\gamma_k\ge2\arsinh(\re q)\ge c\re q$.
\end{proof}

\begin{lem}\label{Q}
\textup{(i)} There are $K$ and $n_0$ such that, for $n\ge n_0$, $Z_n$ and $Z_{2n}$ have no zeros in
\[
U_n=\big\{\zeta:\ |\zeta|<1,\ n\re\zeta\ge K+\tfrac12\sqrt{n|\im\zeta|}\,\big\}\quad\text{nor in}\quad -U_n .
\]
\textup{(ii)} For every $K'$ there is $c_1>0$ such that, for large $n$, they have no zeros within $c_1/n$ of the real interval $|\zeta|\le K'/n$.
\textup{(iii)} For every $\varepsilon>0$ they have no zeros in $|s|\le1-\varepsilon$ if $n$ is large, nor, with $s$ replaced by $1/s$, in the corresponding exterior region.
\end{lem}
\begin{proof}
Outside $|s|=1$ we have $E_n\ne0$, so in (i) and (iii) only $Q_n$ matters.

(i) Let $S=\sum_{k\in\mathcal A\cup\mathcal B}e^{-n\re\gamma_k}$. By Lemma \ref{re}, the momenta with $|\sin\frac k2|<2|y|$ number at most $C(1+n|y|)$, and each contributes at most $e^{-c_0n\xi}$. For the others, $\re\gamma_k\ge\frac{c_0}2(\xi+|\sin\frac k2|)$, and their sum is at most $Ce^{-c_0n\xi/2}$. In $U_n$ this gives
\[
S\le C(1+n|y|)\,e^{-c_0n\xi/2}\le C e^{-c_0K/2}\,\sup_{Y\ge0}(1+Y)e^{-c_0\sqrt Y/4},
\]
which is as small as we like if $K$ is large. The same holds for $2n$ in $U_n$, because $U_n\subset U_{2n}$: $2n\xi\ge2K+\sqrt{n|y|}\ge K+\frac12\sqrt{2n|y|}$. Since $\tanh\frac{n\gamma}2=1+O(e^{-n\re\gamma})$, both $a_n-1$ and $b_n-1$ are $O(S)$. Then $Q_n$ is close to $2$ in $U_n$, and by \eqref{odd} it is close to $4$ in $-U_n$.

(ii) Let $|\re\zeta|\le(K'+1)/n$ and $|\im\zeta|\le c/n$. For $k\ne0$ in $\mathcal A\cup\mathcal B$ write $|k|=\pi j/n$ with $1\le j\le n$, so $|\sin\frac k2|\ge j/n$. With $q$ as in the previous proof, $\re q^2\ge\sigma^2-(\im p)^2\ge j^2/(4n^2)$ if $c$ is small. Hence $\re\gamma_k\ge c'j/n$, and the product of the moduli of the factors with $k\ne0$ is at most $\prod_j\coth(c'j/2)^4$, a constant. The factor $k=0$ of $b_n$ has argument with imaginary part at most $\pi/4$ if $c$ is small, and there $|\tanh|\le1$. So $a_n$, $b_n$ and $Q_n$ are analytic and bounded by a constant in this rectangle. On the real axis all the factors in $a_n$ lie in $(0,1)$. If $\zeta\ge0$ then $0\le b_n<1$ and $Q_n\ge1+a_n\ge1$. If $\zeta<0$ then $b_n<0$ and $Q_n\ge1$. By Cauchy's estimate $|Q_n'|\le Cn$ in the half rectangle, so $Q_n\neq0$ within $c_1/n$ of the interval. There $E_n\ne0$ too if $c_1$ is small, since the zeros of $E_n$ are at $\zeta$ purely imaginary with $|\zeta|\ge\pi/n$. For $2n$ replace $K'$ by $2K'$.

(iii) On $|s|\le1-\varepsilon$ the number $\cosh\gamma_k=s+s^{-1}-\cos k$ stays at a positive distance from $[-1,1]$, uniformly in $k$, and tends to infinity as $s\to0$. So $\re\gamma_k\ge c_\varepsilon>0$, $S\le2ne^{-c_\varepsilon n}\to0$ and $Q_n\to2$. In the exterior use \eqref{odd}, and $Q_n\to4$.
\end{proof}

\subsection{The path}
All the regions below are small neighbourhoods of segments of the half line $s\ge0$, or lie in a small fixed disc around $\zeta=0$. They avoid the cuts $\pm i[1,\infty)$ and are mapped by $s\mapsto\frac12\arsinh s$, or by $\zeta\mapsto\frac12\arsinh e^{-\zeta}$, into $|\beta|<2$. So distances in these regions, in the variable $s$ or $\zeta$, bound $d_n$ from above.

\emph{From $0$ to $s=1-\varepsilon$.} By Lemma \ref{Q}(iii) a fixed neighbourhood of this segment is free of zeros for large $n$, so the cost is $O_\varepsilon(1)$. This proves the last claim of the theorem.

\emph{From there to $\zeta\approx K/n$.} Let $\psi(w)=K+1+w+\sqrt w$ on $\re w>0$. We claim that $\re\psi\ge K+\frac12\sqrt{|\im\psi|}$. Since $|\arg\sqrt w|<\pi/4$, $\re\sqrt w\ge\sqrt{|w|/2}$. If $|w|\ge1$ then $|\im\psi|\le2|w|$ and $\frac12\sqrt{|\im\psi|}\le\sqrt{|w|/2}$. If $|w|<1$ then $|\im\psi|\le2$ and $\frac12\sqrt{|\im\psi|}<1$. This proves the claim. So $w\mapsto\psi(w)/n$ maps the half disc $\{\re w>0,|w|<\eta n\}$ into $U_n$, for a small fixed $\eta$ and large $n$. On the positive axis the hyperbolic density of a half disc of radius $W$ is
\[
\frac{W^2+x^2}{x\,(W^2-x^2)}\le\frac1x+\frac{8x}{3W^2}\qquad(0<x\le W/2).
\]
Therefore the points $w=1$ and $w=\eta n/2$ are at distance at most $\log n+O(1)$. They correspond to $\zeta=(K+3)/n$ and to a $\zeta$ between two positive constants.

\emph{From $\zeta=(K+3)/n$ to $0$.} By Lemma \ref{Q}(ii) with $K'=K+3$, the cost is at most $2(K+3)/c_1$. This gives $d_n(\beta_c)\le\log n+C$.

\emph{Beyond $\beta_c$.} By Lemma \ref{Q} the same three steps, run backwards with $-\zeta$, lead from $\beta_c$ to any fixed $\beta\in(\beta_c,2)$ with cost at most $\log n+C_\beta$. The total is $2\log n+C_\beta$. \qed

\section{Theorem \ref{ising}: lower bounds}\label{lowsec}
Let $N$ be even. Each row and each column of the torus is a cycle, so it has an even number of unsatisfied edges. If $u$ is their total number, then $\sum\sigma_x\sigma_y=2N^2-2u$ with $N^2$ and $u$ even, so the sum is a multiple of $4$. Hence $Z_N(\beta+\frac{i\pi}2)=Z_N(\beta)$. Flipping one sublattice gives $Z_N(-\beta)=Z_N(\beta)$, so $Z_N(\frac{i\pi}2-\beta)=Z_N(\beta)$. So $Z_N(\beta)=p_N(s)$ with $s=\sinh2\beta$ and $p_N$ entire, and by \eqref{kauf} $p_N$ is a polynomial. It is real, and $p_N(-s)=p_N(s)$.

\subsection{From the wall to the bounds}
Let $N=2n$, $\Omega=\C\setminus p_N^{-1}(0)$, and let $\lambda$ be the density of its metric of curvature $-1$. The map $\beta\mapsto\sinh2\beta$ sends $G_n$ into $\Omega$ and $0$ to $0$. Hence $d_n(\beta)\ge d_\Omega(0,s)$.

\emph{On the circle, $\lambda\ge cN$.} Let $|s|=1$. By Lemma \ref{wall} there is a zero $z_1$ within $C/N$ of $s$, and a zero $z_2$ within $C/N$ of a point of the circle at distance $5C/N$ from $s$. So $3C/N\le|z_1-z_2|\le7C/N$. Since $\Omega\subset\C\setminus\{z_1,z_2\}$, $\lambda(s)$ is at least $|z_1-z_2|^{-1}$ times the density of $\C\setminus\{0,1\}$ at a point of modulus at most $1/3$. That density is bounded below there.

\emph{Inside and outside.} Let $\varrho=1+M/N$ and let $\lambda_\varrho(s)=2\varrho/(\varrho^2-|s|^2)$ be the density of $|s|<\varrho$. On $|s|=1$ it is at most $2N/M$, so $\lambda_\varrho\le\lambda$ there if $M=2/c$. Then $\lambda_\varrho\le\lambda$ on $|s|\le1$. Otherwise $\log(\lambda_\varrho/\lambda)$, which tends to $-\infty$ at the zeros, would have a positive maximum at an interior point. Its Laplacian there would be $\lambda_\varrho^2-\lambda^2>0$, which is impossible. In the same way $\lambda(s)\ge|s|^{-2}\lambda_\varrho(1/s)$ on $|s|\ge1$, since $\infty$ is also a puncture of $\Omega$.

\emph{End.} A path in $\Omega$ from $0$ to $s=1$ meets the circle. Up to the first meeting its length is at least the distance from $0$ to the circle in $|s|<\varrho$, which is $\log\frac{\varrho+1}{\varrho-1}\ge\log\frac{2N}M$. A path from $0$ to $s_0>1$ has in addition a part from its last point on the circle to $s_0$. By inversion its length is at least the distance from $1/s_0$ to the circle in $|s|<\varrho$, that is at least $\log\frac{2N}M-C_{s_0}$. This gives the lower bounds of Theorem \ref{ising}. \qed

\subsection{Estimates for $\log|p_N|$}
Write $s=e^{-\zeta}$, $\zeta=x+iy$. Since $\prod_{l\in\mathcal A}2(\cosh\gamma-\cos l)=(2\cosh\frac{N\gamma}2)^2$ and $\prod_{l\in\mathcal B}2(\cosh\gamma-\cos l)=(2\sinh\frac{N\gamma}2)^2$, formula \eqref{kauf} is $p_N=2^{-N^2}\frac12(2s)^{N^2/2}P$ with
\begin{equation}\label{P}
P=\prod_{\mathcal A}2\cosh\tfrac{N\gamma_k}2+2\prod_{\mathcal A}2\sinh\tfrac{N\gamma_k}2-\prod_{\mathcal B}2\sinh\tfrac{N\gamma_k}2 .
\end{equation}
$P$ is analytic in $\zeta$ and has the zeros of $p_N$. For all $\zeta$ let $g_k(\zeta)=|\re\gamma_k|$, which is even in $\zeta$ and in $x$, and put
\[
\varphi(\zeta)=\frac1{4\pi}\int_{-\pi}^{\pi}g_k(\zeta)\,dk .
\]
$|P|$ and $\varphi$ are invariant under $y\mapsto-y$ and $y\mapsto\pi-y$, so we take $0\le y\le\pi/2$. The letters $C,c$ are positive absolute constants that may change.

\begin{lem}\label{est}
Let $|x|\le1$, $0\le y\le\pi/2$ and $e(\zeta)=(1+Ny)e^{-cN|x|}$.
\textup{(i)} For $\mathcal X=\mathcal A$ and $\mathcal X=\mathcal B$, $\big|\frac N2\sum_{\mathcal X}g_k-N^2\varphi\big|\le C\,e(\zeta)$.
\textup{(ii)} $\log|P|\le N^2\varphi+\log4+C\,e(\zeta)$.
\textup{(iii)} There is $B$ with $\big|\log|P|-N^2\varphi\big|\le C$ if $N|x|\ge B\log(2+Ny)$.
\textup{(iv)} $\varphi$ is continuous, harmonic for $x\ne0$, and for $0<y<\pi/2$
\[
\partial_x\varphi(0^+,y)=h(y):=\tfrac1\pi\sin y\,K(\sin y)\ \ge\ \tfrac12\sin y ,
\]
locally uniformly.
\end{lem}
\begin{proof}
(i) Let $x>0$. \emph{Strip of analyticity.} If $0<\tau\le x/2$ and $\kappa=k+i\tau'$ with $|\tau'|\le\tau$, then $\cosh\gamma_\kappa=2\cosh\zeta-\cos\kappa\notin[-1,1]$. Suppose it equals $\cos\theta$. Imaginary parts give $2\sinh x\sin y=-\sin k\sinh\tau'$ up to sign, so $\sin^2y\le\frac1{16}\sin^2k$ and $\cos y\ge1-\frac1{16}\sin^2k$. Real parts give $2\cosh x\cos y\le1+\cosh\tau'\cos k\le1+\cosh\tau'(1-\frac12\sin^2k)$. But the left side is at least $2\cosh x-\frac18\cosh x\sin^2k$, and $2\cosh x>1+\cosh\tau'$, $\frac18\cosh x<\frac12$: a contradiction. So $\gamma_\kappa$ is analytic for $|\im\kappa|<x/2$, with positive real part.

\emph{Case $Nx\ge1$.} By Poisson summation the left side is at most $\frac{N^2}2\sum_{m\ne0}|\hat\gamma(mN)|$, where $\hat\gamma(m)=\frac1{2\pi}\int\gamma_ke^{imk}dk$. Integrating by parts once on $\im\kappa=\pm x/3$ gives $|\hat\gamma(m)|\le|m|^{-1}e^{-|m|x/3}\int|\gamma'_\kappa|\,|d\kappa|$. With $u=\cos\kappa$ and $a=2\cosh\zeta-1$ the last integral is $\int|du|\,|a-u|^{-1/2}|a+2-u|^{-1/2}$ over an ellipse. The two singular points are at distance $2$ and the ellipse has length at most $Cr$ in any disc of radius $r$, so the integral is bounded. The sum is at most $CNe^{-Nx/3}$, which suffices for $y\ge1/4$. For $y<1/4$ we may also assume $x<1/4$, and we integrate by parts twice. One computes
\[
\gamma''=\frac{a'\,[(a'-2)t-(1-t)^2]}{\sinh^3\gamma},\qquad a'=2\cosh\zeta,\ t=\cos\kappa .
\]
Here $|a'-2|\le C|\zeta|^2$ and $|1-t|\le C|\kappa|^2$. Also $|\sinh\gamma|^2\ge c|\kappa-\kappa_0||\kappa+\kappa_0|$, where $\sin\frac{\kappa_0}2=i\sqrt2\sinh\frac\zeta2$. So $\kappa_0=i\sqrt2\,\zeta(1+O(|\zeta|^2))$, and $|\im\kappa_0|-x/3\ge cx$ by the first step. Therefore
\[
\int|\gamma''_\kappa|\,|d\kappa|\le C\int\frac{|\kappa|^4+|\zeta|^2}{|\kappa^2-\kappa_0^2|^{3/2}}|d\kappa|\le C\Big(1+\sqrt{|\zeta|/x}\Big)\le C(1+Ny),
\]
and the left side of (i) is at most $\frac{N^2}2\sum_{m\neq0}(mN)^{-2}e^{-|m|Nx/3}\,C(1+Ny)$.

\emph{Case $Nx\le1$.} We need the bound $C(1+Ny)$. We have $2\cosh g_k=|\cosh\gamma_k-1|+|\cosh\gamma_k+1|$. With $\cosh\gamma_k=u+iv$, $v$ does not depend on $k$ and $u=2\cosh x\cos y-\cos k$ increases on $[0,\pi]$; the right side decreases in $u$ for $u<0$ and increases for $u>0$. So $g_k$ changes its sense at most once on $[0,\pi]$, and never if $y<1/4$, because then $u>0$. Its variation is therefore bounded. The sum minus $\frac N{2\pi}\int g_k$ is at most the variation of $g_k$. This gives $CN$, enough for $y\ge1/4$. For $y<1/4$ use this in the cells centred at the momenta with $|k|\le C(|\zeta|+1/N)$; there $g_k\le C(|\zeta|+1/N)$, and after multiplying by $\frac N2$ the error is $C(1+Ny)$. In the other cells $|\gamma''_k|\le C(|k|+|\zeta|^2|k|^{-3})$, and the midpoint rule gives an error at most $C\int(|k|+|\zeta|^2|k|^{-3})dk\le C$ after multiplying by $\frac N2$. The case $x=0$ follows by continuity.

(ii) We have $|2\cosh w|,|2\sinh w|\le e^{|\re w|}(1+e^{-2|\re w|})$. The number $\sum_{\mathcal X}\log(1+e^{-Ng_k})\le\sum_{\mathcal X}e^{-Ng_k}$ is at most $Ce(\zeta)$ by Lemma \ref{re}, as in the proof of Lemma \ref{Q}(i). Use (i) in the three terms of \eqref{P}.

(iii) If $B$ is large, $\sum e^{-Ng_k}$ is as small as we like. By \eqref{odd} the quotient of $P$ by its first product is then close to $2$ or to $4$, and the logarithm of the modulus of that product differs from $\frac N2\sum_{\mathcal A}g_k$ by a bounded amount.

(iv) For $x>0$, $\partial_x\varphi=\frac1{2\pi}\int\re(\sinh\zeta/\sinh\gamma_k)dk$. As $x\to0^+$ the integrand has only inverse square root singularities, uniformly for $y$ in compact sets. In the limit $\sinh\zeta=i\sin y$. If $\cos k<2\cos y-1$ then $\sinh\gamma_k$ is real and the real part is $0$. Otherwise it is $\sin y\,(1-(2\cos y-\cos k)^2)^{-1/2}$. With $t=\cos k$,
\[
\partial_x\varphi(0^+,y)=\frac{\sin y}{\pi}\int_{2\cos y-1}^1\frac{dt}{\sqrt{(1-t^2)(1-(2\cos y-t)^2)}}=\frac{\sin y}\pi K(\sin y).
\]
Finally $K\ge\pi/2$.
\end{proof}

\subsection{Proof of Lemma \ref{wall}}
By symmetry it is enough to consider $s=e^{-i\theta}$ with $0\le\theta\le\pi/2$. Suppose the lemma is false. Then there are even $N=N_j\to\infty$, $\theta_j\in[0,\pi/2]$ and $C_j\to\infty$, as slowly as we wish, such that $P$ has no zeros in $|\zeta-i\theta_j|<C_j/N$. Move the centre by at most $C_j^{2/3}/N$ to a point $iy_j$ whose distance $\delta_j$ to $\{0,i\pi/2\}$ is at least $C_j^{2/3}/(4N)$, and let $\varrho_j=C_j^{1/3}/N$. For large $j$ there are no zeros in $B_j=\{|\zeta-iy_j|<\varrho_j\}$, and
\[
\varrho_j/\delta_j\to0,\qquad Ny_j\to\infty .
\]

\emph{Local form of $\varphi$.} The function $h$ is analytic in $|y-y_j|<\delta_j/2$, where $|h|\le Ch(y_j)$, because $K(\sin y)$ has only a logarithmic singularity at $\pi/2$. Let $H'=h$, $H(y_j)=0$, and $J_j(x,y)=\im H(y+ix)$. It is harmonic, $J_j=0$ and $\partial_xJ_j=h$ on $x=0$. So $\Phi_j=\varphi-\operatorname{sgn}(x)J_j$ is $C^1$ across $x=0$, hence harmonic in $B_j$. Moreover $J_j=h(y_j)\,(x+O(\varrho_j^2/\delta_j))$ in $B_j$.

\emph{Rescaling.} Put $m_j=N^2h(y_j)\varrho_j$ and
\[
v_j(z)=m_j^{-1}\big(\log|P|-N^2\Phi_j\big)(iy_j+\varrho_jz),\qquad|z|<1 .
\]
It is harmonic because $P$ has no zeros in $B_j$. Since $m_j\ge c\,Ny_j\,C_j^{1/3}$, Lemma \ref{est}(ii) gives $v_j(z)\le|\re z|+o(1)$ uniformly.

\emph{Good points.} We claim that there are $z_j^+$ and $z_j^-$ with $\frac16\le|z_j^\pm|\le\frac13$, at angle at most $\pi/4$ from the positive and from the negative axis respectively, and $v_j(z_j^\pm)\ge|\re z_j^\pm|-o(1)$. Consider the right side; the left is the same. The function $w=N^2\varphi-\log|P|$ is superharmonic for $x>0$ and $w\ge-\log4-Ce(\zeta)$. Write $\zeta'=\zeta-iy_j$ and $x_0=B\log(2+2Ny_j)/N$. If $x_0\le\varrho_j/4$, take $\zeta'=\varrho_j/4$ and use Lemma \ref{est}(iii). If not, start at $\zeta'=x_0$, where $w\le C$. Suppose that $w(\zeta)=W$ with $|\arg\zeta'|\le\pi/4$ and $r=|\zeta'|$. The circle of centre $\zeta$ and radius $r/2$ lies in $x\ge r/5$, and the mean of $w$ over it is at most $W$. Look at the arc of points $\zeta'(1-\frac12e^{i\alpha})$ with $\alpha$ between $0$ and $\frac14$, or between $-\frac14$ and $0$, with the sign that does not increase $|\arg|$ beyond $\pi/4$. By the lower bound for $w$ on the rest of the circle, this arc contains a point where
\[
w\le8\pi\big(|W|+\log4+C(1+Ny_j)e^{-cNr}\big).
\]
Its distance to $iy_j$ is between $0.5\,r$ and $0.54\,r$. Repeat until $r\le\varrho_j/3$. The number $I$ of steps is at most $C\log\log(Ny_j)$, so at the last point
\[
w\le C(\log Ny_j)^C+C\,Ny_j\sum_{i\ge0}(8\pi)^{i+1}e^{-c\,(1.8)^iC_j^{1/3}}=o(Ny_j)+C(\log Ny_j)^C=o(m_j).
\]
All the points used have ordinate $y_j+O(x_0)$ with $x_0=o(y_j)$. If some ordinates exceed $\pi/2$, use the symmetry $y\mapsto\pi-y$. Since $\log|P|-N^2\Phi_j=N^2\operatorname{sgn}(x)J_j-w$ in $B_j$, and $N^2\operatorname{sgn}(x)J_j=m_j(|\re z|+o(1))$ at $\zeta=iy_j+\varrho_jz$, the claim follows.

\emph{Limit.} The $v_j$ are bounded above and $v_j(z_j^+)\ge-1$, so by Harnack's inequality a subsequence converges locally uniformly to a harmonic function $v$ in $|z|<1$, with $v\le|\re z|$, and $z_j^\pm\to z^\pm$ with $v(z^\pm)=|\re z^\pm|$. In the right half disc $\re z-v$ is harmonic, nonnegative, and vanishes at $z^+$. So $v=\re z$ there, and then in the whole disc. But $v(z^-)=|\re z^-|\neq\re z^-$. This contradiction proves the lemma. \qed

\section{Numerical checks}\label{num}
The programs are in the ancillary folder \texttt{anc}. The predictions were written before they were run.
\begin{itemize}\itemsep2pt
\item \emph{Vanishing order, in integers.} With $t=\tanh\beta$, let $W_n(t)$ be the sum of $t^{|E|}$ over even subgraphs of the $n\times n$ torus, so that $W_n=Z_n/\cosh^{2n^2}\beta$. For $n=4,\dots,8$ the series $4\log W_n-\log W_{2n}$ starts at $8n\,t^n$. Control: with the weight $5$ in place of $4$, the series for $n=5,\dots,8$ already fails at order $4$, with coefficient $n^2$. The polynomials were also obtained by exact integer transfer matrices for $n=3,4,6,8$.
\item \emph{Formula \eqref{kauf}} agrees with direct summation for $n=3,4$ at three couplings, to $4\cdot10^{-15}$.
\item \emph{Defect at $\beta_c$.} $D_n(\beta_c)=1.94588$, $1.92487$, $1.92095$, $1.92004$, $1.91981$, $1.91975$ for $n=4,8,\dots,128$, against $3\log\mathcal C=1.91974$, where $\mathcal C=(\theta_2+\theta_3+\theta_4)/(2\eta)$ at modular parameter $i$ is the constant in $Z_n=\mathcal Ce^{fn^2}(1+o(1))$ \cite{ff,sal}.
\item \emph{Zero-free region.} On sampled points of the region $n\re\zeta\ge3+\sqrt{n|\im\zeta|}$, $|\zeta|<1$, the minimum of $|Q_n|$ is $1.999$ for $n=8,\dots,512$. On the line $\re\zeta=0.3/n$, outside the region, it falls below $0.17$ for $n\ge32$.
\item \emph{Low temperature side.} On the reflected sample $|Q_n-4|\le0.1$, and $Q_n\ge2.66$ on $-6/n\le\zeta\le0$, for $n=8,\dots,512$.
\item \emph{Cost.} With $\eta=0.3$ the middle part of the path costs $\log n-1.609$ for $n=10^3$ to $10^6$.
\item \emph{The wall.} Let $\varrho(y)$ be the distance from $e^{-iy}$ to the nearest zero of $Z_N$, in the variable $\zeta$, found with the argument principle in steps of $10\%$. At $y=0$, $1/N$ and $5/N$ we get $N\varrho=2.58$, $1.60$ and $0.82$ for $N=16,\dots,128$. At $20/N$ and at the fixed points $\pi/4$, $1.2$ and $\pi/2$ it is below $0.5$ and tends to decrease. Control: at $\re\zeta=0.2$, off the circle, the same procedure gives $N\varrho=3.4$, $6.1$, $11.9$ for $N=16,32,64$. (A first run of this control failed because the phase turned too much between sample points. All values were recomputed with turns below one radian.)
\item \emph{Lemma \ref{est}.} For $N=16,\dots,256$ the excess $\log|P|-N^2\varphi-\log4$ is at most $0.3\,(1+Ny)e^{-Nx/2}$ on the sampled points, and $|\log|P|-N^2\varphi|\le0.80$ at $Nx=2\log(2+Ny)$. At $y=0.1$ the quotient $\partial_x\varphi/h$ is $1.0257$, $1.0026$, $1.0003$ at $x=1.5\cdot10^{-3}$, $1.5\cdot10^{-4}$, $1.5\cdot10^{-5}$. We had predicted an error below $10^{-3}$ at the first of these, which was wrong: the convergence is linear in $x$.
\item \emph{Separate code.} A program written later, without reusing the others, counts the states exactly for $N=4$ and $N=6$. The polynomials $p_N$ are even, of degree $16$ and $36$, and agree with \eqref{kauf} to $10^{-10}$ at five couplings, two of them complex. In the variable $s$ the largest distance from a point of $|s|=1$ to the nearest root is $2.25/N$ and $2.32/N$. At $60$ points of the arc $0.013\le y\le1.554$, in the variable $\zeta$ and in steps of $10\%$, the largest value of $N\varrho$ is $2.49$, $2.26$, $2.06$, $1.70$ for $N=8,16,32,64$.
\end{itemize}

\section{What is not settled}
We do not know whether the term $\log\log n$ in \eqref{low} is needed for other models; for the planar Ising model it is not. The general lower bound uses only the size of $Z_n$ and the locality of the interaction, so it cannot by itself say where the zeros are. The argument says nothing about the mass gap of gauge theories: there the open problem is to bound $d_n$ from above.

\noindent\small\emph{Acknowledgement of a further source.} Comparing $16\log Z_M$ with $\log Z_{2M}$ on a zero-free strip, for lattice gauge theory, also appears in the public notes of the GitHub user \texttt{arhancanli} (repository \texttt{yang-mills-mass-gap}, file \texttt{zeros/ZEROS.md}).
\end{document}